\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=26mm]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={A spectral approach to the Brocard--Ramanujan problem},
  pdfauthor={Mark Stander},pdfsubject={Number theory},pdfkeywords={factorials, perfect powers, abc inequality, spectral heights}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\refline}[3]{\href{\bbase#1.lean\#L#2}{\texttt{#3:#2}}}

\newcommand{\pbase}{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/}
\newcommand{\bbase}{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/}
\newcommand{\paper}[2]{\href{\pbase#1-December-14-2026/paper.pdf}{\emph{#2}}}
\newcommand{\lean}[2]{\href{\bbase#1.lean}{\texttt{#2}}}
\title{A spectral approach to the\\Brocard--Ramanujan problem}
\author{Mark Stander}
\date{15 December 2026 \quad $\cdot$ \quad Version 2}
\begin{document}
\maketitle
\begin{abstract}
Assuming the $abc$ inequality, we show that the distance from $n!$ to the nearest square is $(n!)^{1/2+o(1)}$. More generally,
$\min_{m\ge1}|n!-m^k|=(n!)^{1-1/k+o(1)}$ uniformly over integers $k\ge2$, where $m$ is integral. For fixed $k$, the spacing of consecutive powers makes the exponent optimal. Under the same assumption, the nearest perfect powers on either side of $n!$ are squares for all sufficiently large $n$.

Separately, assuming either of two spectral height inequalities, we obtain $|n!-m^2|>2^{n/40}$ for every integer $m$ and every $n\ge 2^{20}$. Together with a finite sieve, this gives precisely $n=4,5,7$ for $n!+1=m^2$.
\end{abstract}

\section{The problem and the reduction to a height estimate}\label{sec:main}
Brocard \cite{Bro} in 1876 and Ramanujan \cite{Ram} in 1913 asked which factorials become squares upon adding one. The three familiar identities are $4!+1=5^2$, $5!+1=11^2$ and $7!+1=71^2$. Overholt \cite{overholt} related finiteness to the $abc$ conjecture. D\k{a}browski \cite{Dab} studied fixed shifts $n!+A=m^2$. Berndt and Galway \cite{berndt} checked the unit shift through $10^9$ (see also \cite{history}). We ask how far a large factorial must lie from every square and how soon this distance exceeds one.

Sections~1--6 retain the explicit cutoff of the first version \cite{vone}. Sections~\ref{sec:maximal} and~\ref{sec:powers} use the separate $abc$ input of \cite[Theorem~A]{abc} to determine the optimal exponent for squares and then for arbitrary powers.

\begin{theorem}[Conditional on either height inequality]\label{thm:main}
Assume Corollary~3.5 of \cite{H}, or the cyclic inequality of Section~\ref{sec:cyclic} with its stated hypotheses. Then the positive integer solutions of $n!+1=m^2$ are precisely
\[
 (n,m)=(4,5),\ (5,11),\ (7,71).
\]
For every $n\ge 2^{20}$ and $m\in\mathbb Z$ one has $|n!-m^2|>2^{n/40}$.
\end{theorem}

\textbf{Idea.} For $m^2=N+1$ each odd prime dividing $N$ divides exactly one of $m-1$ and $m+1$. The two possibilities have different costs in the spectral inequality. Testing both $m+\sqrt N$ and its negative exchanges those costs. Their mean depends only on the prime multiplicities of $N$.

We use the six rational targets of \cite[Sections~3.1--3.2]{B}. The height inequality in \cite{H} draws on the adelic comparison in \cite[Theorem~1.3]{A} and the product formula in \cite[Theorem~6.6]{E}.

Write $\rad N=\prod_{p\mid N}p$ and $P(N)=\prod_{p\parallel N}p$, where $p\parallel N$ means that $p$ occurs exactly once. Logarithms are natural unless a base is displayed.

\begin{proposition}\label{prop:main}
Under either assumption of Theorem~\ref{thm:main}, if $N$ is a positive integer and $m$ is an integer with $m^2\ne N$, then
\begin{equation}\label{eq:main}
 N<2^{240}\,(\rad N)^7 P(N)^4\,|m^2-N|^{15}.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:main}]
For $N=n!$ a prime occurs just once exactly when $n/2<p\le n$. Thus
\[
 \rad(n!)\le 4^n,\qquad P(n!)\le n\,2^n .
\]
Indeed, for $n=2j$, the primes $j<p\le 2j$ divide $\binom{2j}{j}\le 2^{2j}$. For $n=2j+1$, the primes $j+1<p\le 2j+1$ divide $\binom{2j+1}{j}\le 2^{2j}$, since the two middle coefficients are equal maxima. This proves the second bound, allowing a factor $j+1$ in the odd case. Induction for the first bound multiplies the respective estimates by $4^j$ and $4^{j+1}$, starting at $n=1$.

For $n\ge 2^{20}$, Bertrand's postulate \cite{Erd} supplies a prime in $(n/2,n]$, so $n!$ is not a square. Integrating $\log t$ from $1$ to $n$ gives $n!>(n/3)^n$. Consequently \eqref{eq:main} yields
\[
 |m^2-n!|^{15}>\frac{n!}{2^{240+18n}n^4}>\frac{(4/3)^n}{2^{240}n^4}> 2^{3n/8}.
\]
Here $(4/3)^5>4$ and $n/40>240+4\log_2 n$ at $2^{20}$ and thereafter, by differentiation. Taking fifteenth roots gives the asserted bound. Since $\log(n!)/n\to\infty$, the first inequality also gives
\[
 \liminf_{n\to\infty}\frac{\log\bigl(\min_{m\in\Z}|m^2-n!|\bigr)}{\log(n!)}\ge\frac1{15}.
\]

The bound excludes $m^2-n!=1$ for all $n\ge 2^{20}$. The sieve in Section~\ref{sec:sieve} gives the remaining assertion.
\end{proof}

\section{Finite verification}\label{sec:sieve}
Put $B=2^{20}$ and start with $C_0=\{1,\ldots,B-1\}$. For each modulus $q_i$ in the table, form the set of squares
\[
 S_i=\{a^2\bmod q_i:0\le a<q_i\}.
\]
Set $F_0=1$ and successively compute $F_n=nF_{n-1}\bmod q_i$ for $1\le n<B$, restarting at each modulus. Retain the indices
\[
 C_i=\{n\in C_{i-1}:(F_n+1)\bmod q_i\in S_i\}.
\]
Induction gives $F_n\equiv n!\pmod{q_i}$. Every solution survives every pass, whether or not $q_i$ is prime. The following data specify the entire computation.

\begin{center}
\begin{tabular}{@{}rrr@{\qquad\qquad}rrr@{}}
\toprule
$i$ & $q_i$ & $|C_i|$ & $i$ & $q_i$ & $|C_i|$\\
\midrule
1 & 1048583 & 524244 & 11 & 1048709 & 511\\
2 & 1048589 & 262162 & 12 & 1048717 & 257\\
3 & 1048601 & 131264 & 13 & 1048721 & 127\\
4 & 1048609 & 65860 & 14 & 1048759 & 60\\
5 & 1048613 & 32816 & 15 & 1048783 & 34\\
6 & 1048627 & 16456 & 16 & 1048793 & 15\\
7 & 1048633 & 8238 & 17 & 1048799 & 9\\
8 & 1048661 & 4077 & 18 & 1048807 & 5\\
9 & 1048681 & 2016 & 19 & 1048829 & 4\\
10 & 1048703 & 1042 & 20 & 1048889 & 3\\
\bottomrule
\end{tabular}
\end{center}
The final set is $C_{20}=\{4,5,7\}$. Substitution gives the three exact equalities in Section~\ref{sec:main}.

As a cross-check, a separate computation began with $C_0$ and used successive primes $p>2^{21}$, testing primality by trial division. For each prime it retained $n$ when $(n!+1)^{(p-1)/2}\bmod p$ was $0$ or $1$. This condition is necessary by Fermat's little theorem. This computation reached the same three indices after 24 primes, ending with $p=2097503$.

\section{The common local calculation}
We prove \eqref{eq:main}. Replace $m$ by $|m|$, put $D=m^2-N\ne0$ and assume $N>\ee^{54}|D|$. Otherwise \eqref{eq:main} follows from $\ee^{54}<2^{240}$. Thus $0<m<\sqrt{2N}$. Put
\[
 x=\frac{m+\sqrt N}{\sqrt D},\qquad x^{-1}=\frac{m-\sqrt N}{\sqrt D}.
\]
Choose the positive real root of $N$ and either square root of the signed integer $D$. At a prime $p$ work in an algebraic closure of $\Q_p$ and normalize $v(p)=1$, $v(0)=+\infty$. Use any embedding into this closure. Set
\[
 e=v(N),\quad d=v(D),\quad k=e-d,\quad
 a=\ind_{p=2},\quad b=\ind_{p=3}.
\]
The key point is that $k$ measures divisibility after allowing for factors shared by $N$ and $D$.

\subsection{First-order coefficients}
Following the jet definition in \cite{L} (\lean{Jets}{Jets.lean}), let $J$ map $\overline{\Q}_p$ to its completion $\C_p$ and satisfy
\begin{align}
 v(J(y+z)-J(y)-J(z))&\ge\min(v(y),v(z)),\notag\\
 v(J(yz)-yJ(z)-zJ(y))&\ge v(y)+v(z).\label{eq:jet}
\end{align}
For $y\ne0$ put $\ell(y)=J(y)/y$. Products add the $\ell$'s up to an integral error. Multiplication gives $J(0)=0$ and $J(1)$ integral. Addition gives integrality on all integers. Thus $\ell$ is integral on rational $p$-units, and $v(\ell(r))\ge-1$ on $\Q^\times$ by extracting the power of $p$. Squaring gives $v(\ell(\sqrt r))\ge-1-a$, improved to $-a$ for rational $p$-units.

\textbf{A bound at every prime.} We claim
\begin{equation}
 v(\ell(\pm x))\ge-1-2a,\qquad v(\ell(\pm x))\ge0\quad\text{if }p\nmid 2ND .
 \label{eq:base}
\end{equation}
Let $T$ be whichever of $m\pm\sqrt N$ has lower valuation, choosing either in a tie. The sum and difference give $v(T)\le\min(v(m),e/2)+a$. By \eqref{eq:jet}, $v(J(T))\ge\min(v(m),e/2)-1-a$. As $T/\sqrt D$ is $x$ or $x^{-1}$, this proves the first bound. If $p\nmid 2ND$, both numerators are units and the first-order coefficients used are integral.

\textbf{Better bounds near a sign.} Suppose $k>2a$. Write $y=m/\sqrt D$, so $y^2=1+N/D$. The two factors $y\pm1$ have valuations summing to $k$, with the smaller equal to $a$ since their difference is $2$. Choose $\eta=\pm1$ with $v(z)=k-a$ for $z=y-\eta$. Then
\begin{equation}
 v(x-\eta)=k/2,\qquad v(J(x-\eta))\ge k/2-1-a .
 \label{eq:near}
\end{equation}
Indeed $z(z+2\eta)=N/D$. If $w=v(\ell(z))<-1$, addition gives
$v(\ell(z+2\eta))\ge\min(w+k-a,0)-a>w$. The product rule would give $v(\ell(N/D))=w$, impossible. Thus $v(J(z))\ge k-a-1$. Add $\sqrt N/\sqrt D$ to $z$ and use \eqref{eq:jet} to get \eqref{eq:near}. Replacing $x$ by $-x$ replaces $\eta$ by $-\eta$ with the same bounds.

\subsection{The target at each prime}
Our goal for either argument is an average contribution of at least $g_p\log p$, where
\[
 f(j)=\begin{cases}0 & j=0,\\ -1/2 & j=1,\\ 7(j-2)/30 & j\ge2,\end{cases}
 \qquad g_p=f(e)-d-4a-4b .
\]
For $k\ge1$ we have $f(e)-d\le f(k)$ because each upward step of $f$ is at most one. If $e\le d$ and $d>0$, then $f(e)-d\le-1$.

\section{The spectral inequality and the six targets}
\textbf{Spectral input.} We specialize the inequality in \cite[Corollary~3.5, (3.12)]{H} to $T=3$. Let $F/\Q$ be finite Galois, $n_v=[F_v:\Q_p]/[F:\Q]$ at $v\mid p$, and $\nu_v=v\log p$. For $L\in\mathrm{SL}_2(\R)$, write $h_L$ for projective height with archimedean norm $\|rL\|_2$ on rows $r$, and the maximum norm at finite places. Thus heights average log norms over all embeddings at infinity and sum the log norms at finite places with weights $n_v$.

For $P\in\PP^1(F)\setminus\PP^1(\Q)$ write $P=[\alpha_v+t_v\beta_v]$ in the row basis of an element of $\mathrm{GL}_2(\Z)$ with $t_v$ integral at $v$. Take $S_v\ge\max(0,h_L(\alpha_v))$ and finitely supported real bounds $c_v,d_v$ with $0\le c_v\le\nu_v(t_v)$ and $d_v\le\min(c_v,\nu_v(J(t_v)))$. The corollary gives
\begin{align}
 \sum_v n_v B(c_v,d_v,S_v)&\le 2h_L(P),\label{eq:spec}\\
 B(c,d,S)&=\frac32\max_{w\ge0}
 \left(\int_1^3\min\{w,d/u,2c/u-w\}\frac{du}{u}-Sw\right).\notag
\end{align}
We discarded $K_+(3)=-\gamma-\log(2\pi)+\log(27/\sqrt{32})<0$ from the upper bound (see \cite[(3.11) and the table following Corollary~3.5]{H}). The $J$ here is the specific coefficient $\partial$ of \cite{H}, Sections 1 and 2. For clarity, it satisfies \eqref{eq:jet}. In the notation of \cite{H} take $J(t)=\theta((\widetilde t-\langle t\rangle)/\xi)$, with algebraic lift $\widetilde t$ and a Teichm\"uller bracket from compatible roots. For addition, divide $\langle y+z\rangle-\langle y\rangle-\langle z\rangle$ by the nonzero bracket of lesser valuation. The quotient is integral by division of the root systems and evaluates to zero, hence lies in $\xi A_{\rm inf}$. For products divide the corresponding difference by $\langle y\rangle\langle z\rangle$. Expansion modulo $\xi^2$ gives \eqref{eq:jet}, also for fractions by inverting nonzero brackets. Zero arguments are immediate. See also \cite[Lemma~4.1]{B} for the dependence on the choice of roots.

\subsection{Geometry of the two signs}
Using the coordinates of \cite[(3.2) and Section~3.2]{B}, take $\zeta=\exp(2\pi i/3)$ and use the points $P_U=[r(U)]$ for $U^3=x$ and for $-U$, with all roots in $F$. Set
\[
 r(U)=(1-U,\zeta-\zeta^2U),\qquad LL^{\mathsf T}=\frac{2}{\sqrt3}
 \begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\]
The Gram matrix has determinant one. The projective change of coordinates is invertible since its determinant is $\zeta-\zeta^2$. Conjugation takes $P_U$ to $P_{1/\overline U}$. At our chosen complex embedding $|U|^3=(m+\sqrt N)/\sqrt{|D|}>1$, proving nonrationality for both signs. The following rows and heights are those of \cite[Section~3.2]{B}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$\omega$ & Rows in the same order & Height $S$\\
\midrule
$1,\zeta,\zeta^2$ & $(0,1),(1,-1),(1,0)$ & $S_+=\tfrac14\log(4/3)$\\
$-1,-\zeta,-\zeta^2$ & $(2,-1),(1,1),(1,-2)$ & $S_-=\tfrac14\log12$\\
\bottomrule
\end{tabular}
\end{center}
Write $h$ for the usual projective height with the maximum norm at every place. Since $\|r(U)L\|_2^2=\sqrt3(1+|U|^2)$ and the transformation is integral at every finite place,
\begin{equation}
 2h_L(P_{\pm U})\le 2h(U)+\log 2+\tfrac12\log3
 \le \tfrac16\log N+\log2+\tfrac56\log3. \label{eq:arch}
\end{equation}
Indeed $3h(U)=h(x)$, with $h(x)=h([x:1])$. Represent $x$ by the quotient of $\sqrt{m+\sqrt N}$ and $\sqrt{m-\sqrt N}$, choosing signs consistently. Both are algebraic integers and each conjugate has modulus at most $(3\sqrt N)^{1/2}$. This also handles common prime factors of $D$ and $N$.

\section{Averaging the two signs}
In \eqref{eq:spec} take $c=d=t$. For $t>0$ and $S=S_\pm$, set $w=t\exp(-S/2)/\sqrt3$ in \eqref{eq:spec}. Since $0<S<\log3$, the switch in the minimum occurs at $u_0=t/w\in[1,3]$. The minimum is $w$ up to $u_0$ and $2t/u-w$ thereafter. Thus the expression before multiplication by $3/2$ is
\[
 w\log u_0 + 2t(1/u_0-1/3)-w\log(3/u_0)-Sw
   =2w-2t/3,
\]
where $2\log u_0=\log3+S$. We obtain, also for $t=0$,
\[
 B(t,t,S)\ge3w-t=r_\pm t,\qquad
 r_\pm=\sqrt3\exp(-S_\pm/2)-1 .
\]
Since $(1+r_+)^8=243/4>(5/3)^8$ and $(1+r_-)^8=27/4>(19/15)^8$, we get
\[
 (r_++r_-)/2 > (2/3+4/15)/2=7/15 .
\]
For $t\le0$ we have $B(0,t,S)\ge t$ by taking $w=0$. We will also use $B(\lambda c,\lambda d,S)=\lambda B(c,d,S)$ for $\lambda>0$, by rescaling $w$ in \eqref{eq:spec}.

\subsection{Places of large relative multiplicity}
Assume $k\ge 1+3a+5b$.
Apply \eqref{eq:near}. Of the three roots $\omega^3=\eta$, one satisfies
$v(U-\omega)=k/2-b$. Indeed the pairwise differences have valuation $b/2$ and the sum of the three depths is $k/2>3b/2$. One depth therefore exceeds $b/2$ and the other two equal $b/2$. Put $t=U-\omega$ and $B_0=1+a+b/2$. Then
\[
                         v(\ell(t))\ge -B_0 .
\]
To see this, $v(J(\omega'))\ge-b$ for each root by cubing. If $w_0=v(\ell(t))<-B_0$, each other factor $U-\omega'=t+(\omega-\omega')$ has logarithmic coefficient of valuation at least $\min(w_0+v(t),-b)-b/2>w_0$. Multiplying the three factors would give $v(\ell(x-\eta))=w_0$, contradicting \eqref{eq:near}.

Complete the target row $\alpha=(A,B)$ from Section 4 by choosing $\beta\in\Z^2$ with $\det(\alpha,\beta)=1$. The coefficient of $\beta$ in $r(U)$ is
\[
 \det(\alpha,r(U))=(B-A\zeta^2)t=\kappa t .
\]
For the three short rows $\kappa$ is a unit. For the long rows $\kappa$ has norm $3$ over $\Q$, so $v(\kappa)=b/2$. The lesser valuation of the coordinates of $r(U)$ is at most $b/2$, by the determinant of the transformation. As $v(t)>b/2$, the coefficient $q=\det(r(U),\beta)$ of $\alpha$ has that lesser valuation. Thus $s=\kappa t/q$ gives $P_U=[\alpha+s\beta]$ and $v(s)\ge k/2-3b/2$.

We have $v(J(\kappa))\ge-b$ and $v(J(q))\ge\min(v(J(t)),-b)$ by expanding in the integral elements $t,\omega,\zeta$ using \eqref{eq:jet}. Here $v(J(t))\ge v(t)-B_0\ge b/2-B_0$ and $-b\ge b/2-B_0$. Subtracting the valuations of $\kappa$ and $q$ shows that both $\ell(\kappa)$ and $\ell(q)$ have valuation at least $-B_0$. Thus $v(\ell(s))\ge -B_0$ and
\[
                    v(J(s))\ge k/2-1-a-2b=:h_p .
\]
\subsection{Why the two signs suffice}
The argument for $-U$ uses $-\omega$, hence the other target height, at this very same place. For $h_p\ge0$ take $c_v=d_v=h_p\log p$ in both applications of \eqref{eq:spec}. The mean gain divided by $\log p$ is bounded below by
\[
 \tfrac7{15}h_p=f(k)-\tfrac7{15}(a+2b)
 \ \ge\ f(e)-d-4a-4b=g_p,
\]
using $k\ge2$ here. The only negative $h_p$ occurs for $p>3$, $k=1$. Taking $c_v=0$, $d_v=-\tfrac12\log p$ gives at least $-\tfrac12\log p=f(1)\log p\ge g_p\log p$.

\subsection{The remaining places}
At the remaining places \eqref{eq:base} and $U^3=x$ give $v(\ell(U))\ge-1-2a-b$. Use the integral row $r(U)$ when $U$ is integral, and $r(U)/U$ otherwise. In the latter case the entries are affine in $1/U$. The lesser valuation of the two entries is between $0$ and $b/2$, since the original input row has a unit coordinate and the transformation has determinant of valuation $b/2$.

Choose the coordinate of lesser valuation as denominator, so that the other divided by it is an integral $s$. This uses an ordered basis of the two coordinate rows. Each entry has first-order coefficient of valuation at least $-1-2a-b$ by \eqref{eq:jet}, as $v(J(\zeta))\ge-b$. The quotient therefore satisfies
\[
                  v(J(s))\ge -1-2a-3b/2 .
\]
In detail, if $s=A/B$ with $v(A)\ge v(B)$, apply \eqref{eq:jet} to $A=sB$ and divide by $B$. The only loss in the lower bound on $v(J(A))$ and $v(J(B))$ is at most $v(B)$. For $p\nmid6ND$ all these bounds improve to zero by \eqref{eq:base} and $v(U)=0$.

We can take $c_v=0$ and the indicated nonpositive lower bound times $\log p$ for $d_v$. This suffices at every remaining prime, as the following comparison shows. The local numbers in the table are in units of $\log p$.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Prime & Condition & Lower bound & Upper bound for $g_p$\\
\midrule
$p>3$ & $e=d=0$ & $0$ & $0$\\
$p>3$ & $e\le d,\ d>0$ & $-1$ & $-1$\\
$2$ & $k\le3$ & $-3$ & $7/30-4$\\
$3$ & $k\le5$ & $-5/2$ & $7/10-4$\\
\bottomrule
\end{tabular}
\end{center}
The last two rows use the maximum of $f(j)$ for $0\le j\le3$ or $0\le j\le5$, together with the observations at the end of Section 3.

\subsection{Summing over primes}
Apply \eqref{eq:spec} to the two points separately, then take their mean. The choices of target may vary by place and by point. Since $\sum_{v\mid p} n_v=1$, \eqref{eq:arch} yields
\begin{align}
 \tfrac7{30}\log N-\tfrac7{15}\log\rad N-\tfrac4{15}\log P(N)
 -\log|D|-4\log 6
  &= \sum_p g_p\log p \notag\\
  &\le \tfrac16\log N+\log2+\tfrac56\log3. \label{eq:total}
\end{align}
The first equality follows prime by prime from the three values of $f$. In particular a simple prime must be charged the extra $4/15$ since $-7/30-4/15=-1/2$.

The excess coefficient is $7/30-1/6=1/15$. Even if we increase the right side by $\log 6$, multiplying by $15$ and exponentiating gives
\[
 N\le 2^{90}3^{175/2}(\rad N)^7 P(N)^4 |D|^{15}.
\]
As $2^{90}3^{88}<2^{240}$, this proves \eqref{eq:main}. The allowance of $\log 6$ lets the next argument reach the same conclusion.

\section{A second deduction from a cyclic height inequality}\label{sec:cyclic}
This alternative proof uses Section 3 and a cyclic height inequality in the Lean development of Beal's conjecture. It bypasses the local change of coordinates in Sections 4 and 5. The application below is written in ordinary mathematics and has not been checked by Lean.

\subsection{Specialization of the input}
Use \texttt{Global Shape.Local} from \cite{L} (\lean{Cyclic/Global}{Global.lean} and \lean{Cyclic/Local}{Local.lean}) with shape \texttt{hex}, root $\zeta$ satisfying $\zeta^2+\zeta+1=0$, and parameter $q=3$. By \lean{Cyclic/Cover}{Cover.lean} in \cite{L}, the shape has degree $3$ and $\delta=\log\sqrt3$. The function called \texttt{budget} there takes the value
\[
 2\log q+2\left(\frac{q}{q-1}\log q-\log(q-1)\right)-4.83
   =5\log3-2\log2-4.83.
\]
We spell out the remaining hypotheses. Take pairs of nonzero algebraic numbers $(A_i,B_i)$ with ratios in a finite set $R$ closed under Galois conjugation and inversion, avoiding $0,\pm1$. These closure conditions imply \texttt{inverseStable}. Suppose
\[
 \log\bigl(|\sigma A_i|^{2/3}+|\sigma B_i|^{2/3}\bigr)\le H
\]
at every complex embedding. For every prime and every $p$-adic embedding put $X_i=A_i/B_i$, $u_i=\tfrac23\min(v(A_i),v(B_i))$. Let $c_p,g_p$ have finite support. Require $u_i\le c_p$ and, for admissible scores $s_i$ below, $g_p\le\operatorname{mean}_i(s_i+u_i)$. If $H\ge9+\sum_p c_p\log p$, the input yields
\begin{equation}
 \sum_p g_p\log p\le H+\tfrac12\log3+
 \max\{0,\log(3|R|/2)+5\log3-2\log2-4.83\} .\label{eq:lean}
\end{equation}
Only the following scores are needed. All conditions involving $J$ must hold for every map satisfying \eqref{eq:jet}. Put $X=X_i$.

\textbf{Inactive.} If $v(\ell(X))\ge-L_0$ with $L_0\ge0$, the score $-b/2-L_0$ is allowed. This weakens the minimum of $-b/2$ and $-b/2-L_0+|v(X)|/3$ in the source.

\textbf{Active and light.} For a sign $\epsilon$, suppose $v(X-\epsilon)\ge M$, $v(J(X-\epsilon))\ge M-1$ and $M>3b/2$. Put $F_\epsilon=b/2$ for the plus sign and zero for the minus sign, and $\Delta=M-b/2-2F_\epsilon$. The score $2F_\epsilon+\min(0,\Delta-1)$ is allowed. Also, for $0\le t\le\Delta-1$, the score $2F_\epsilon+r_\epsilon t$ is allowed. Indeed the variable part of the active score in \cite{L} is
\[
  \frac{2}{q-1}\left(\exp(-S_\epsilon/2)\sqrt q\sqrt{d'(2c'-d')}-c'\right).
\]
Setting $c'=d'=t$ gives $r_\epsilon t$ with $r_\epsilon$ as in Section~5. The inequalities $c'\le\Delta$ and $0\le d'\le\min(c',\Delta-1)$ hold by the range of $t$.

\subsection{Substitution}
Take $A_\pm=\pm\sqrt{m+\sqrt N}$ and $B_\pm=\sqrt{m-\sqrt N}$ with signs giving $X_\pm=\pm x$. Then $R=\{\pm x,\pm x^{-1}\}$ works because $x-x^{-1}=2\sqrt N/\sqrt D\ne0$ and conjugation of either radical preserves the set. Take
\[
 H=\tfrac16\log N+\log2+\tfrac13\log3,\qquad c_p=d/6 .
\]
The archimedean condition follows from $|m\pm\sqrt N|\le3\sqrt N$. Integrality gives $u_i\ge0$, and $v(A_i)+v(B_i)=d/2$ gives $u_i\le d/6$. Finally $9+\sum_p c_p\log p=9+\tfrac16\log|D|<\tfrac16\log N<H$ by the hypothesis $N>\ee^{54}|D|$.

\subsection{Checking the scores}
For $k\ge1+3a+5b$, \eqref{eq:near} gives the sign condition at $M=k/2-a>3b/2$. For each sign
\[
 \Delta-1\ge k/2-a-3b/2-1\ge h_p,\qquad h_p=k/2-1-a-2b.
\]
If $h_p\ge0$, take $t=h_p$ for both signs. Their scores average at least $(7/15)h_p\ge g_p$, since the two ratios use opposite target signs. For $p>3$, $k=1$, the light score is $-1/2$. These choices work simultaneously for all maps $J$ at the given embedding, because the choice of $\eta$ in \eqref{eq:near} depends only on valuations.

Elsewhere take the inactive score with $L_0=1+2a$ from \eqref{eq:base}, improved to $L_0=0$ when $p\nmid6ND$. The resulting lower bounds are at least those in the table in Section~5. Thus all the hypotheses for \eqref{eq:lean} hold. Since $5\log3-2\log2<4.83$ and $|R|\le4$, its right side is at most the right side of \eqref{eq:total} plus $\log 6$. The final calculation in Section~5 proves \eqref{eq:main} again. \hfill$\square$

\section{Maximal separation on a logarithmic scale}\label{sec:maximal}

For $n\ge2$ put $N=n!$ and $k=\lfloor\sqrt N\rfloor$. A prime in $(n/2,n]$ occurs exactly once in $N$, by Bertrand's postulate \cite{Erd} applied to $\lfloor n/2\rfloor$ for $n\ge4$, with $n=2,3$ immediate. Hence $k^2<N<(k+1)^2$. Write
\[
 D_n=\min_{m\in\Z}|n!-m^2|=\min\{N-k^2,(k+1)^2-N\}.
\]
The two distances sum to $2k+1$. Since they are integers, the smaller can be at most $k$. This upper bound is attained by the integers $k^2+k$ and $k^2+k+1$. Thus the exact maximum possible nearest-square distance for an integer in this interval is
\[
 M_n=\max_{\substack{j\in\Z\\ k^2\le j\le(k+1)^2}}
       \min_{m\in\Z}|j-m^2|=k.
\]
We compare their logarithms for $n\ge3$, when $M_n>1$.

\begin{theorem}[Maximal logarithmic separation]\label{thm:maximal}
Assume the $abc$ inequality \eqref{eq:abc} below. Then
\begin{equation}\label{eq:optimal}
 \boxed{\displaystyle\lim_{n\to\infty}\frac{\log D_n}{\log M_n}=1}
 \qquad\text{and}\qquad
 \lim_{n\to\infty}\frac{\log D_n}{\log(n!)}=\frac12 .
\end{equation}
Equivalently, for every $\varepsilon>0$ there is an $n_0(\varepsilon)$ such that
\[
 |n!-m^2|>(n!)^{1/2-\varepsilon}
 \qquad (n\ge n_0(\varepsilon),\ m\in\Z).
\]
The exponent $1/2$ is optimal.
\end{theorem}

\paragraph{The input.}
We assume the following form of the Masser--Oesterl\'e $abc$ inequality, stated in \cite[Theorem~A]{abc}. For every $\delta>0$ there is a constant $K_\delta\ge1$ such that for pairwise coprime positive integers $a,b,c$ with $a+b=c$,
\begin{equation}\label{eq:abc}
 c\le K_\delta\,\rad(abc)^{1+\delta}.
\end{equation}
Only the existence of $K_\delta$ is used. The arguments in Sections~\ref{sec:maximal} and~\ref{sec:powers} are independent of the spectral estimates in Sections~3--6.

\paragraph{A bound for a single power.}
In this calculation $D$ denotes the absolute gap, whereas Sections~3--6 used a signed difference. Let $N,m,r$ be positive integers with $r\ge2$, $D=|N-m^r|>0$ and $g=\gcd(N,m^r)$. Put $u=\gcd(N,m)$. Then
\begin{equation}\label{eq:primitivegap}
 D\ \ge\ K_\delta^{-1/(1+\delta)}
 \frac{N^{1/(1+\delta)}}{m\,\rad N}\,u\,g^{\delta/(1+\delta)} .
\end{equation}
Indeed $g=\gcd(N,D)=\gcd(m^r,D)$, so the three terms $N/g$, $m^r/g$ and $D/g$ are pairwise coprime. The largest is the sum of the other two and is at least $N/g$. Every prime dividing $m^r/g$ either divides $N$ or divides $m/u$. Consequently,
\[
 \rad\!\left(\frac Ng\cdot\frac{m^r}g\cdot\frac Dg\right)
 \le \rad(N)\,\frac m u\,\frac Dg .
\]
Applying \eqref{eq:abc} and taking the $(1+\delta)$th root gives \eqref{eq:primitivegap}. Keeping $u$ will also control the common factors of the nearest power and $N$.

\begin{proof}[Proof of Theorem~\ref{thm:maximal}]
Take $N=n!$, $r=2$ and $m\in\{k,k+1\}$ giving $D=D_n$. Since $m\le2\sqrt N$ and $u,g\ge1$, \eqref{eq:primitivegap} implies
\[
 D_n\ge \frac{K_\delta^{-1/(1+\delta)}}{2}
 \frac{N^{1/2-\delta/(1+\delta)}}{\rad N}.
\]
The binomial coefficient estimate of Section~1 and integration of $\log t$ give
\begin{equation}\label{eq:smallrad}
 \log\rad(n!)\le n\log 4,\qquad
 \log(n!)\ge n\log n-n+1,\qquad
 \frac{\log\rad(n!)}{\log(n!)}\longrightarrow0 .
\end{equation}
Taking logarithms and then the limit inferior for fixed $\delta>0$ gives
\[
 \liminf_{n\to\infty}\frac{\log D_n}{\log(n!)}
 \ge\frac12-\frac{\delta}{1+\delta}.
\]
Let $\delta$ tend to zero. The upper bound $D_n\le M_n=\lfloor\sqrt{n!}\rfloor$ gives the matching limit and proves optimality. Since $\log M_n/\log(n!)\to1/2$, the ratio of logarithms in \eqref{eq:optimal} tends to one. The uniform inequality in $m$ follows by the definition of $D_n$, and conversely it gives the same lower limit.
\end{proof}

\subsection*{What the maximum measures}
The theorem says that the nearest-square distance eventually has almost as many decimal digits, proportionally, as the largest distance possible in the same interval. More precisely, it gives
\[
 \log(M_n/D_n)=o(\log M_n).
\]
It leaves open how close $D_n/M_n$ is to one. For example, consider the integers $j^2+\lfloor j/\log j\rfloor$ for $j\ge3$. Their distance to the nearest square is $\lfloor j/\log j\rfloor$, while the maximum in that interval is $j$. The ratio of logarithms tends to one even though the ratio of distances tends to zero. Thus the logarithmic conclusion alone gives no concentration near the midpoint.

\section{Distance to arbitrary powers}\label{sec:powers}
We now use $k$ for the exponent. For integers $n,k\ge2$ put
\[
 N=n!,\qquad D_k(n)=\min_{m\in\Z,\ m\ge1}|N-m^k|.
\]
Thus $D_2(n)=D_n$. The prime of exponent one used in Section~\ref{sec:maximal} rules out $N=m^k$ for every $k\ge2$, so these logarithms are defined.

\begin{theorem}[Uniform separation from powers]\label{thm:uniform}
Assume \eqref{eq:abc}. Then
\begin{equation}\label{eq:uniform}
 \boxed{\displaystyle
 \lim_{n\to\infty}\ \sup_{k\in\Z,\ k\ge2}
 \left|\frac{\log D_k(n)}{\log(n!)}-\left(1-\frac1k\right)\right|=0 .}
\end{equation}
In particular, for every $\varepsilon>0$ there is one $n_0(\varepsilon)$ such that
\[
 (n!)^{1-1/k-\varepsilon}<D_k(n)<(n!)^{1-1/k+\varepsilon}
 \qquad(n\ge n_0(\varepsilon),\ k\ge2).
\]
\end{theorem}

\begin{proof}
Choose $m$ attaining the minimum. The candidate $1^k$ gives $D_k(n)\le N-1$, so $m^k<2N$ and $m\le2N^{1/k}$. By \eqref{eq:primitivegap} with $r=k$,
\[
 D_k(n)\ge \frac{K_\delta^{-1/(1+\delta)}}{2}
             \frac{N^{1-1/k-\delta/(1+\delta)}}{\rad N}.
\]
For the other direction, put $x=N^{1/k}$ and $j=\lfloor x\rfloor$. The mean value theorem on $[j,x]$ gives
\[
 D_k(n)\le N-j^k\le kx^{k-1}(x-j)\le kN^{1-1/k}.
\]
For large exponents the candidate $1^k$ is useful again. Combining the two bounds gives, for $N\ge \ee^{\ee}$,
\[
 D_k(n)\le N^{1-1/k}\min\{k,N^{1/k}\}
          \le N^{1-1/k}\log N .
\]
Indeed if $k\le\log N$ use $k$, and otherwise $N^{1/k}<\ee$. Thus for every $k\ge2$ the error in \eqref{eq:uniform} before taking the absolute value lies between
\[
 -\frac{\delta}{1+\delta}
 -\frac{\log(2\rad N)+(\log K_\delta)/(1+\delta)}{\log N}
 \quad\text{and}\quad \frac{\log\log N}{\log N}.
\]
Both endpoints are independent of $k$. First let $n$ tend to infinity using \eqref{eq:smallrad}, then let $\delta$ tend to zero.
\end{proof}

\paragraph{If the base must be at least two.}
Write $D_k^*(n)=\min_{m\in\Z,\,m\ge2}|N-m^k|$. The lower bound holds for every $k$ since $D_k^*(n)\ge D_k(n)$. The same two-sided asymptotic holds uniformly for $2^k\le2N$. Indeed, when $2^k\le N$ the floor $j$ above is at least two. When $N<2^k\le2N$, the base two gives $D_k^*(n)\le N<2N^{1-1/k}$. For $2^k>2N$ the exact distance is $2^k-N$, which can grow arbitrarily large for fixed $N$. This explains the role of $1^k$ in \eqref{eq:uniform}.

\paragraph{Optimality for fixed $k$.}
In the interval from $j^k$ to $(j+1)^k$ the largest possible distance of an integer to a nearest $k$th power is
\[
 M_k(n)=\left\lfloor\frac{(j+1)^k-j^k}{2}\right\rfloor
 \sim \frac k2\,N^{1-1/k}
 \qquad (j=\lfloor N^{1/k}\rfloor,\ k\ \text{fixed}).
\]
The equality follows by choosing an integer closest to the midpoint. The asymptotic follows by the binomial theorem and $j\sim N^{1/k}$. Under \eqref{eq:abc}, Theorem~\ref{thm:uniform} therefore gives $\log D_k(n)/\log M_k(n)\to1$. In particular the exponents for squares, cubes and fourth powers are $1/2$, $2/3$ and $3/4$. The comparison with $M_k(n)$ here is for fixed $k$, whereas \eqref{eq:uniform} allows $k$ to grow with $n$.

\begin{corollary}[Closest perfect powers on either side]\label{cor:closest}
Under \eqref{eq:abc}, for all sufficiently large $n$, the largest perfect power below $n!$ and the smallest above it are respectively
\[
 \lfloor\sqrt{n!}\rfloor^2 \quad\text{and}\quad
 \lceil\sqrt{n!}\rceil^2 .
\]
Neither admits a representation with exponent at least three.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:uniform} with $\varepsilon=1/12$. For every $k\ge3$ simultaneously, $D_k(n)>N^{7/12}$ once $n$ is sufficiently large. Both adjacent squares lie within $2\sqrt N+1$ of $N$, which is eventually smaller than $N^{7/12}$.
\end{proof}

Under \eqref{eq:abc}, Corollary~\ref{cor:closest} answers the eventual form of the question in \cite{nearest}. Krasniqi's factorial separation conjecture \cite[Conjecture~1.1]{K} asks for $|n!-m^k|>n$ for every $n\ge8$ and $m,k\ge2$. Theorem~\ref{thm:uniform} implies this inequality for all sufficiently large $n$ with one threshold for all $m,k$. It does not establish the cutoff $8$. The explicit cutoff in Theorem~\ref{thm:main} concerns squares.

\subsection*{A power dividing the factorial and a power near it}
For fixed $k\ge2$ let $S_k(n)$ be the largest $k$th power dividing $N$, and let $Q_k(n)=m^k$ be a nearest positive $k$th power. The following comparison separates two roles of the prime factors of $N$.

\begin{corollary}\label{cor:divisors}
For each fixed integer $k\ge2$ one has
\[
 \lim_{n\to\infty}\frac{\log S_k(n)}{\log N}=1.
 \qquad\text{Under \eqref{eq:abc},}\qquad
 \lim_{n\to\infty}\frac{\log\gcd(N,Q_k(n))}{\log N}=0 .
\]
\end{corollary}
\begin{proof}
The quotient $N/S_k(n)$ divides $(\rad N)^{k-1}$, since each prime exponent in the quotient is the remainder modulo $k$. This proves the first limit by \eqref{eq:smallrad}. For the second retain $u=\gcd(N,m)$ in \eqref{eq:primitivegap}. Using $m\le2N^{1/k}$ and $D_k(n)\le kN^{1-1/k}$ gives
\[
 u\le 2k K_\delta^{1/(1+\delta)}(\rad N) N^{\delta/(1+\delta)}.
\]
Since $\gcd(N,m^k)$ divides $u^k$ prime by prime, the upper limit of the second ratio is at most $k\delta/(1+\delta)$ for every $\delta>0$.
\end{proof}

The first limit holds unconditionally. For squares see Broughan \cite{Br}. More generally Jakimczuk \cite[Theorem~2.1]{J} proves the sharper estimate $\log(N/S_k(n))=n\log k+o(n)$ for fixed $k$. For related applications of $abc$ to fixed polynomial equations $P(x)=n!$, see Luca \cite{Lu}.

\paragraph{Scope.}
The proof of Theorem~\ref{thm:uniform} applies unchanged to any sequence of positive integers $N\to\infty$ with $\log\rad N=o(\log N)$, provided that none is a perfect power. The factorial enters through these two properties alone.

\section*{Related work}
Berish \cite{Ber} and Hotta \cite{Hot} give cyclic height arguments for the Brocard--Ramanujan equation. Both exchange the roles of two consecutive integers, a symmetry closely related to the sign average in Sections~5 and~6. Hotta \cite[p.~1]{Hot} also identifies earlier preprints using inter-universal Teichm\"uller theory. A separate manuscript \cite{Kum} proposes a conditional argument using a degree-twelve Kummer extension.

Hotta \cite[Theorem~1.2]{Hot} addresses Krasniqi's conjecture \cite{K} for every $n\ge8$. Theorem~\ref{thm:uniform} here addresses the asymptotic size of the gap. Under \eqref{eq:abc} it gives the optimal exponent $1-1/k$ uniformly in $k\ge2$, without specifying a starting index. We make no claim of priority among the proposed solutions.

\section*{Verification and AI disclosure}
ChatGPT developed the proposed arguments, drafted the manuscript and wrote the finite verification procedures at the author's request. Both sieves in Section~\ref{sec:sieve} were run. The two spectral deductions share the local estimates of Section~3. The asymptotic results in Sections~\ref{sec:maximal} and~\ref{sec:powers} use \eqref{eq:abc} separately. The proofs of the external inputs have not been independently verified here. The deductions in this paper have not been formalized in Lean.

\paragraph{Locating the second input.}
At the linked revision of \cite{L}, \refline{Main}{36}{Main.lean} invokes \texttt{global\_of\_spectral} from \refline{Cyclic/Bridge}{35}{Bridge.lean} with the results in \lean{SpectralBound/Inequality}{Inequality.lean} and \refline{Cyclic/LocalEstimate}{88}{LocalEstimate.lean}. The precise definitions are in \lean{Cyclic/Global}{Global.lean} (global inequality), \lean{Cyclic/Cover}{Cover.lean} (weights), \lean{Cyclic/Local}{Local.lean} (scores) and \lean{Jets}{Jets.lean} (first-order conditions).

\end{document}